\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,mathtools,microtype}
\usepackage[a4paper,left=27mm,right=27mm,top=23mm,bottom=25mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Eight exact Mahler measures from the table of Hokken, Mehrabdollahei and Ringeling},pdfauthor={Huimin Zheng},pdfsubject={Proof draft, Hexagon edition}}
\pdftrailerid{}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\mi}{\mathrm m}
\newcommand{\dd}{\mathrm d}
\newcommand{\KM}{K_2^{\mathrm M}}
\newcommand{\wtw}{\mathbin{\widetilde\wedge}}
\DeclareMathOperator{\Arg}{arg}
\begin{document}
\begin{center}
{\Large\bfseries Eight exact Mahler measures from the table of\\[3pt]
Hokken, Mehrabdollahei and Ringeling\par}
\smallskip
{\large Huimin Zheng\par}
\smallskip
{\small Proof draft \quad 1 January 2027}
\end{center}

\begin{abstract}
Hokken, Mehrabdollahei and Ringeling gave numerical predictions for eight
integer polynomials whose Mahler measures appear to be rational multiples of
odd quadratic Dirichlet \(L\)-derivatives. We determine all eight multiples.
We first bound the order of the coordinate symbol in Milnor \(K_2\) over the
field of the two relevant endpoints. In the two genus-one cases a reciprocal
involution reduces this step to a conic. Specialization gives an integral
regulator lattice, in which a certified real integral isolates the coefficient.
\end{abstract}

\section{The eight identities}
For a nonzero polynomial \(P\) in two variables, use the logarithmic measure
\[
 \mi(P)=\int_0^1\!\!\int_0^1
 \log|P(e^{2\pi i s},e^{2\pi i t})|\,\dd s\,\dd t .
\]
For a negative fundamental discriminant \(-f\), put
\(K_f=\Q(\sqrt{-f})\), \(\chi_{-f}(n)=(\frac{-f}{n})\) and
\(d_f=L'(\chi_{-f},-1)\).
\begin{theorem}\label{main}
For the polynomials \(P_f\) in Table~2 of Hokken, Mehrabdollahei and
Ringeling~\cite{hmr}, equivalently those specified in \eqref{input} below,
\(\mi(P_f)=r_f d_f\), with
\[
\begin{array}{c|rrrrrrrr}
 f &43&52&56&68&111&132&228&696\\ \hline
 r_f &2/7&2/21&1/15&1/18&1/54&1/30&1/54&1/252 .
\end{array}
\]
\end{theorem}

The polynomials and the eight predicted numbers are due to
Hokken, Mehrabdollahei and Ringeling. Their acknowledgments credit Steven
Charlton with a polynomial settling the strong existence question at
conductor \(68\). The assertion here specifies the coefficient of their
displayed polynomial. Boyd and Rodriguez Villegas, with an appendix by
Dunfield~\cite{brv}, developed the reciprocal-curve and endpoint method
used below. Vandervelde's Theorem~7 and Corollary~10~\cite{vandervelde}
already give the rational line in the conductor-\(43\) example. Indeed its
normalization is rational over \(\Q\), its edge polynomials are cyclotomic,
and its unique toric point \((1,-1)\) has tangent cone proportional to
\(v^2+43u^2\) in the coordinates \(u=x-1,\ v=y+1\). We determine the
coefficient by keeping an integral denominator throughout.

The argument has two independent inputs. Algebraic \(K\)-theory gives an
explicit \(q_f\) with \(q_f\mi(P_f)/d_f\in\Z\). A direct enclosure of the
original Mahler integral then singles out one integer. Theorem~\ref{main}
concerns these eight specified polynomials.

\section{Polynomials and the Jensen chain}
Put \(u=x+x^{-1}\) and write \(a=x^\ell A(u)\), \(b=x^\ell B(u)\). The
table below specifies integral polynomials \(P_f\) by
\begin{equation}\label{input}
 P_f=a(y^2+1)+by,\qquad
 A=(\lambda S^2-T)/4,\qquad B=(\lambda S^2+T)/2 .
\end{equation}
In the last column an index \(j\) denotes a factor \(\Phi_j(x)\) of \(a\),
with repetitions indicating multiplicity.
\begin{center}\small
\begin{tabular}{@{}r r r l l l@{}}
\toprule
\(f\)&\(\ell\)&\(\lambda\)&\(S(u)\)&\(T(u)\)&indices of \(a\)\\
\midrule
43&4&1&\(2u^2+u-14\)&\((2-u)(39u+94)\)&\(2,2,14\)\\
52&4&4&\(u^2-u-3\)&\(4(2-u)(4u+5)\)&\(6,14\)\\
56&4&1&\(2u^2-u-8\)&\((2-u)(15u+26)\)&\(10,12\)\\
68&4&1&\(2u^2-u-8\)&\((2-u)(19u+30)\)&\(6,18\)\\
111&4&3&\(u^2+u-4\)&\((4-u^2)(u^2-10u+13)\)&\(6,9\)\\
132&4&4&\(u^2-6\)&\(4(2-u)(8u+17)\)&\(2,2,6,10\)\\
228&4&4&\(u^2+u-8\)&\(12(2-u)(4u+11)\)&\(2,2,18\)\\
696&6&3&\(u^3-9u^2-2u+36\)&\((4-u^2)(u-3)^2(u^2+60u+108)\)&\(4,4,3,6,12\)\\
\bottomrule
\end{tabular}
\end{center}
Expansion gives \(\gcd(a,b)=1\) in each row. The accompanying exact
polynomial check compares \eqref{input} with the original coefficient
vectors. In particular \(\mi(a)=0\).

On \(x=e^{i\theta}\), \(u=2\cos\theta\) is real. The two roots in \(y\)
are reciprocal and the sign of the discriminant in real coordinates is the
sign of \((B+2A)(B-2A)=\lambda S^2T\). Where it is positive we take the
unique root with \(|y|>1\), orienting its arc by increasing \(\theta\).
Where it is negative both roots lie on the unit circle. Write \(\Gamma\)
for the resulting chain on the smooth projective normalization of \(P_f=0\).
At a zero of \(a\) the large root continues through a pole. Its logarithm
has an integrable singularity and introduces no endpoint.

Here and below
\[
 \eta(x,y)=\log|x|\,\dd\Arg y-\log|y|\,\dd\Arg x .
\]
Since \(|x|=1\) on \(\Gamma\), Jensen's formula in \(y\) gives
\begin{equation}\label{jensenchain}
 2\pi\mi(P_f)=-\int_\Gamma\eta(x,y).
\end{equation}
To describe the boundary, it is important to check both factors of the
discriminant. For \(43,132,228\), \(S\) has no root in \([-2,2]\) and
\(T>0\) on \((-2,2)\). For \(52,56,68\) the single interior root of \(S\)
lies below the interior root of \(T\). The former lies in
\((-4/3,-13/10)\) for \(52\) and in \((-9/5,-7/4)\) for \(56,68\).
For \(111\) the interior root \(r\) of \(S\) satisfies
\(r>17/11\) and \(r^2-10r+13=17-11r<0\). For \(696\) the sole interior
root lies in \((-2,-19/10)\), where \(u^2+60u+108<0\). This follows from
the derivative of the cubic \(S\) and its values \(-4,451/1000,4\) at
\(-2,-19/10,2\). Thus zeros of \(S\) in the interior create no active
endpoints.

\section{The endpoint field and an integral annihilator}
Let \(\tau(x,y)=(x,y^{-1})\). A simple interior zero of \(T\) gives a
ramification point of the \(x\)-map and is fixed by \(\tau\). All other
boundary is supported at two points \(p,q\) over one value \(x=\epsilon\).
Here \(\epsilon=-1\) for \(111\) and \(\epsilon=1\) for the other seven
rows. Direct substitution gives \(a(\epsilon)\ne0\), \(B=2A\) and \(y=-1\).
The local parameter \(\theta-\theta_0\) at \(e^{i\theta_0}=\epsilon\)
makes \(u-2\epsilon\) vanish to order two. Since \(T\) has a simple zero
there and \(S\ne0\), the normalized branches pass through \(y=-1\) with
opposite nonzero real slopes. The large root switches sheets across the
node. Hence \(p,q\) occur with opposite unit coefficients. The sum of the
coefficients at the remaining boundary points is zero.

For the six rows of shape \(T=c(2-u)(du+e)\), a conic model is
\[
 v^2=g(x)=-\lambda c(dx^2+ex+d),\qquad
 v=(2ay+b)/h,\quad h=x^3 S(u)(x-1).
\]
Indeed \(b^2-4a^2=gh^2\). In table order \(43,52,56,68,132,228\), the
values \(g(1)\) are \(-172,-208,-56,-68,-528,-912\). Thus both points over
the active node are \(K_f\)-rational. For \(111,696\) write
\(T=(4-u^2)R(u)^2 U(u)\), with \(R=1,u-3\), respectively, and \(U\) the
displayed monic quadratic. Now take
\[
 g(x)=-3x^2 U(u),\qquad h=x^{\ell-1}S(u)R(u)(x-x^{-1}).
\]
The quartic \(g\) is squarefree and \(g(\epsilon)=-f\). These are the two
genus-one rows. In both of them simultaneous inversion
\(\sigma(x,y)=(x^{-1},y^{-1})\) sends \(v\) to \(v/x^2\). Its fixed field
has generators \(u,z=v/x\) satisfying \(z^2=-3U(u)\). Indeed \(x\)
satisfies \(x^2-ux+1=0\) and \(v=xz\). This conic has the point
\((2\epsilon,\sqrt{-f})\) over \(K_f\).

\begin{lemma}\label{kill}
In \(F=K_f(C)\), with \(C\) the normalization, let
\(\xi=\{x,y\}\in\KM(F)\). The following integers satisfy \(M\xi=0\).
Here \(N\) kills the tame residues.
\[
\begin{array}{c|rrrrrrrr}
 f&43&52&56&68&111&132&228&696\\ \hline
 N&14&42&60&18&18&30&18&12\\
 M&14&42&60&18&36&30&18&24
\end{array}
\]
\end{lemma}
\begin{proof}
At \(x=0,\infty\), \(y\) is a unit with residue a root of
\(y^2+c_0y+1\), where \(c_0=2\) in the six conic rows and \(c_0=1\)
in the other two. The orders divide \(2,3\), respectively. A zero or pole
of \(y\) at a finite nonzero \(x\) lies above a zero of \(a\), and its
tame symbol is a power of that root of unity. In all other cases \(x,y\)
are both units. The cyclotomic indices in \eqref{input} give the stated
even integers \(N\). In particular \(N\xi\) is unramified at every point.

On a conic with a \(K_f\)-point, the function field is \(K_f(t)\).
Bass--Tate exactness identifies the everywhere unramified symbols in
\(\KM(K_f(t))\) with constants from \(\KM(K_f)\)~\cite[Ch.~III,
\S\S6--7]{weibel}. Evaluate the constant at \(p\). With a uniformizer
\(\pi_p\), the multiplicative specialization is
\[
 {\rm lc}_p(h)=\overline{h\pi_p^{-\operatorname{ord}_p h}}.
\]
It induces a map on Milnor \(K_2\). For \(\{h,1-h\}\), a zero or a
value \(1\) leaves one leading unit equal to \(1\), a pole gives a pair
\(b,-b\), and all other reductions are Steinberg pairs. The specialization
fixes constants. Hence \(N\xi\), which specializes to \(N\{1,-1\}=0\),
vanishes in each of the six rows.

For the two genus-one rows, transfer \(N\xi\) to the fixed field of
\(\sigma\). Compatibility of transfer with tame symbols, by the norms of
residue fields, makes its transfer unramified on that conic. It is therefore
constant. Restricting back gives \(N(\xi+\sigma\xi)=2N\xi\), since
\(\{1/x,1/y\}=\{x,y\}\). At \(p\) this constant specializes to
\(2N\{\epsilon,-1\}=0\). This proves the last two annihilations.
\end{proof}

\section{Integral specialization at the two endpoints}
For a field \(E\), let
\[
 W(E)=(E^\times\otimes_{\Z} E^\times)/
       \langle(-a)\otimes a : a\in E^\times\rangle,\qquad
 \delta [z]=(1-z)\wtw z .
\]
Here \(a\wtw b\) is the class of \(a\otimes b\), and the brackets
\([z]\) generate the free group on \(E\setminus\{0,1\}\). We use the
integral tensor quotient of Burns, de Jeu, Gangl, Rahm and
Yasaki~\cite[\S3.1]{burns}. By the presentation of Milnor \(K_2\) and
Lemma~\ref{kill}, there are integers \(n_i\) and functions \(h_i\in
F\setminus\{0,1\}\) such that
\begin{equation}\label{wedge}
 M x\wtw y=\sum_i n_i\,h_i\wtw(1-h_i).
\end{equation}
Fix the complex embedding of \(K_f\). The Bloch--Wigner dilogarithm \(D\)
extends continuously by zero at \(0,1,\infty\) and satisfies
\(\dd D(h)=\eta(h,1-h)\). Bilinearity of \(\eta\) and \(\eta(-h,h)=0\)
show that \(V=\sum_i n_i D(h_i)\) satisfies \(\dd V=M\eta(x,y)\)
away from finitely many points. \(V\) is continuous on all of \(C(\C)\).
Since \(\tau^*\eta=-\eta\), \(V+V\circ\tau\) is constant on the connected
curve. All \(\tau\)-fixed boundary points therefore have the same \(V\)
value. Their coefficients sum to zero. Integrating on subarcs and
passing to their endpoints in \eqref{jensenchain} yields
\begin{equation}\label{ends}
 2\pi M\mi(P_f)=\pm\bigl(V(p)-V(q)\bigr).
\end{equation}

At \(p\) let \(\beta_p=\sum n_i[h_i(p)]\), retaining the values other than
\(0,1,\infty\). This is an integral element of \(\ker\delta_{2,K_f}\).
Indeed apply \({\rm lc}_p\) to \eqref{wedge}. Terms omitted at zeros and
ones vanish in \(W(K_f)\). The leading units at a pole are negatives of
one another and vanish there as well. The left side is \(M\epsilon\wtw(-1)=0\),
as \(M\) is even. The sign in the convention for \(\delta\) does not affect
its kernel. Thus \(V(p)=D(\beta_p)\) with the same statement at \(q\).

Put \(k_f=|K_2(\mathcal O_{K_f})|\). For the discriminants here,
Theorem~3.4(iii) of~\cite{burns} sends an integral \(\delta\)-cycle to
\(K_3(K_f)_{\rm tf}^{\rm ind}\) with real regulator \(D(\beta)\), after
removing the conventional factor \(i\) and fixing a universal sign.
Corollary~4.10(i) gives an element of index \(k_f\) in this infinite cyclic
group with regulator \(-12(2\pi)\zeta'_{K_f}(-1)=2\pi d_f\).
Here \(\zeta_{K_f}=\zeta L(\chi_{-f},\cdot)\), \(L(\chi_{-f},-1)=0\)
and \(\zeta(-1)=-1/12\). Consequently
\begin{equation}\label{grid}
 D(\beta)\in (2\pi d_f/k_f)\Z,\qquad
 M k_f\,\mi(P_f)/d_f\in\Z .
\end{equation}
The second inclusion follows from \eqref{ends}. The needed \(k_f\) are the
unstarred entries of Belabas and Gangl~\cite[\S7]{bg}.

For \(f=43\) one can halve the multiplier in \eqref{grid}.
The conic \(v^2=-39x^2-94x-39\) has the rational point \((-1,4)\).
Over \(\Q(C)\), \(14\xi\) is unramified and thus constant. Specializing
at this point gives \(14\{-1,{\rm lc}(y)\}=0\), including when \(y\)
has a zero or pole. Choose \eqref{wedge} over \(\Q(C)\). The two points
above \(x=1\) are conjugate. Since \(D(\bar z)=-D(z)\), their values of
\(V\) are opposite. Equations \eqref{ends} and \eqref{grid} with \(k_{43}=1\)
give \(7\mi(P_{43})/d_{43}\in\Z\).

\begin{center}\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
\(f\)&\(k_f\)&integral multiplier \(q_f\)&cells&
 enclosure of \(q_f\mi(P_f)/d_f\)&integer\\
\midrule
43&1&7&512&\((1.996,2.004)\)&2\\
52&1&42&512&\((3.979,4.019)\)&4\\
56&2&120&512&\((7.953,8.040)\)&8\\
68&8&144&512&\((7.970,8.030)\)&8\\
111&6&216&1024&\((3.983,4.015)\)&4\\
132&4&120&512&\((3.993,4.007)\)&4\\
228&12&216&512&\((3.994,4.006)\)&4\\
696&42&1008&512&\((3.988,4.012)\)&4\\
\bottomrule
\end{tabular}
\end{center}
The decimal endpoints are exact rationals. We describe the enclosure so
that the arithmetic and analytic parts of the proof can be checked
separately.

\section{Certified isolation of the integer}
Let \(s=\sqrt{\lambda}|S(u)|\) and \(T_+=\max(0,T)\). The Jensen
integrand, including the leading coefficient, is the continuous function
\[
 J(u)=\log\bigl((s^2+|T|+2s\sqrt{T_+})/4\bigr).
\]
For \(T\ge0\) this follows from the real quadratic formula. For \(T<0\)
the argument is \(|A|\). Coprimality of \(a,b\) keeps the logarithm
finite, including at a root of \(a\). With \(u(t)=2(1-t^2)/(1+t^2)\),
the half-angle substitution gives
\begin{equation}\label{quad}
 \mi(P_f)=\frac{2}{\pi}\int_0^1
       \frac{J(u(t))+J(-u(t))}{1+t^2}\,\dd t .
\end{equation}
On an equal subinterval \([t_j,t_{j+1}]\) use
\([u(t_{j+1}),u(t_j)]\) for the full range of \(u\). Evaluate \(J\) by
outward-rounded interval arithmetic, taking the square root of the
positive part by its endpoints. Multiplying the resulting enclosure of the
integrand by the width and summing gives a bound on the integral, including
cells that meet a branch point.

The functional equation of the primitive odd quadratic character gives
\[
 d_f=\frac{f^{3/2}}{4\pi}L(\chi_{-f},2).
\]
The root number is \(+1\) by the quadratic Gauss sum. After \(2^{15}\)
terms in the Dirichlet series, the absolute tail is at most \(2^{-15}\).
The certificate also checks \(d_f\) using a separate rapidly convergent
integral. With \(c=\pi/f\), put
\(\theta_\chi(t)=\sum_{n\ge1}\chi(n)n e^{-cn^2t}\). Poisson summation
gives \(\theta_\chi(1/t)=t^{3/2}\theta_\chi(t)\). Split its Mellin
transform at \(1\) and remove the simple gamma pole at \(s=-1\). This gives
\[
 d_f=\frac12\int_1^\infty \theta_\chi(t)(t^{-1}+t^{1/2})\,\dd t .
\]
For the term \(n\), with \(a=cn^2\), the integral of the two weights
against \(e^{-at}\) is \(E_1(a)+a^{-3/2}\Gamma(3/2,a)\).
Using \(t^{-1}+t^{1/2}\le1+t\) for \(t\ge1\), the absolute tail starting
at \(n=v\), including the factor \(1/2\), is bounded by
\[
 \frac{\bigl(2/(cv)+1/(c^2v^3)\bigr)e^{-cv^2}}
      {2(1-e^{-c(2v+1)})}.
\]
Take \(v=129\). The two \(d_f\) intervals overlap and their common
enclosure is positive. Dividing the enclosures from \eqref{quad} by this
enclosure and multiplying by \(q_f\) gives the preceding table. Each open
interval contains exactly the indicated integer. Division by \(q_f\)
proves Theorem~\ref{main}.

\section*{Verification files}
The \href{https://github.com/huiminZheng-collab/hmr-table2-exact-mahler-measures/tree/v1.0}{public source archive (v1.0, 30 November 2026)}
includes the integer coefficient vectors in ascending order
and a PARI/GP check of the identities, cyclotomic factors, coprimality and
squarefree discriminants in \eqref{input}. The Python program reproduces
the enclosure table from \eqref{quad} at 128-bit working precision using
Arb~\cite{arb}. The Lean supplement proves the functional-equation
normalization for primitive odd characters. Its positive specialization
takes self-duality and root number \(+1\) as hypotheses. The geometric
argument and the certified quadrature are given in this paper and the
accompanying scripts.

\paragraph{Disclosure.} This manuscript was primarily generated with AI.
AI tools also assisted in preparing the verification programs. At submission
no part of the proof has been checked and understood by a human.
The draft has not undergone external peer review.

\end{document}